\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\kerop}{\operatorname{ker}}

\title{Verification-Gated Recovery of Hidden Quadratic Subspaces\\
in Cubic Boolean Polynomials}
\author{Joshua Mangold\\
Independent Researcher\\
\texttt{josh@mangoldcloud.com}\\
ORCID: 0009-0006-2289-0720}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study the planted independent-space problem for cubic Boolean
polynomials: a cubic polynomial $f$ over $\F_2$ that has degree at most
two on an unknown subspace $U$ of dimension $h$ (codimension $k=n-h$).
Given such a subspace, the signed phase sum $\sum_x(-1)^{f(x)}$ reduces
to $2^k$ quadratic Gauss sums. We give a verification-gated recovery algorithm
that, from a \emph{single} suitably random in-subspace contraction,
reconstructs $U$ by binary linear algebra: take the kernel $K$ of the
contraction, form the constraint space $C(K)=\{v:T(v,K,K)=0\}$ of the
cubic part's trilinear form $T$, and verify the result exactly. Our main theorem gives the \emph{exact}
probability, under the planted distribution $\mathcal{P}_3(n,h)$, that
one fixed in-subspace contraction attains full rank and satisfies
$C(K)=U$:
\[
  \prod_{i=0}^{k-1}\Bigl(1-2^{i-(h-1)}\Bigr)\;
  \prod_{i=0}^{k-1}\Bigl(1-2^{i-\binom{d-1}{2}}\Bigr),
  \qquad d=2h-n,
\]
provided $\binom{d-1}{2}\ge k$. Hence the first in-subspace sample
succeeds with this probability, where Algorithm~1 of Bl\"aser et al.\
needs about $h$ in-subspace samples and their Algorithm~2 a constant
number $C\ge4$ together with a shrunk-subspace computation. Every output
is verified, so the method is zero-error: within its sampling budget
it returns a verified independent space or reports failure. We benchmark against Algorithm~1 of Bl\"aser et al.\ on
genuine $\mathcal{P}_3$ instances and report measured, failure-inclusive
sample counts. The underlying $2^{-k}$ sampling rate is unchanged; no
subexponential improvement is claimed.
\end{abstract}

\section{Introduction}

Let $f$ be a cubic Boolean polynomial over $\F_2$ in $n$ variables and
consider the signed phase sum
\[
  Z(f)=\sum_{x\in\F_2^n}(-1)^{f(x)} .
\]
If $f$ has degree at most two on a subspace $U$ of codimension $k$
(an \emph{independent space} of $f$~\cite{blaser2026}; equivalently,
the trilinear form of Section~\ref{sec:prelim} vanishes on $U^3$),
then $f$ is quadratic on each of the $2^k$ cosets of $U$, and $Z(f)$
is a sum of $2^k$ quadratic Gauss sums, each computable in polynomial
time. Finding $U$ is the \emph{planted
independent-space} problem of Bl\"aser, Gullans, Hangleiter, Liu and
Qiao~\cite{blaser2026}, who give recovery algorithms with sample
complexity $\tilde O(2^k)$ for $h\ge(1/2+\varepsilon)n$ and conjecture
hardness for $h\le(1/2-\varepsilon)n$. We work in the same regime
$2k<n$; nothing here bears on the hardness conjecture, where the rank
filter below is vacuous.

\paragraph{Contribution.} Algorithm~1 of~\cite{blaser2026} collects
$h$ linearly independent accepted vectors and spans them. Their
Algorithm~2 collects a constant number $C\ge4$ of accepted
contractions and computes their canonical shrunk subspace with the
algorithm of~\cite{iqs2018}. We show that one good vector already
determines $U$ once the whole tensor is used, not only the sampled
contractions:
for $a\in U$ of full contraction rank $2k$, the kernel
$K=\kerop T(a,\cdot,\cdot)$ lies inside $U$, and the constraint space
$C(K)$ recovers $U$ with the exact probability of
Theorem~\ref{thm:main}. Exterior-algebra peeling repairs an excess of
one dimension, and every accepted subspace is verified
exactly, so failures are reported rather than silent. This is the
cubic analogue of the one-vector phenomenon for UOV oil
subspaces~\cite{pebereau2023}; contraction rank as an invariant is from
alternating trilinear form equivalence~\cite{beullens2022}.

\paragraph{What is not claimed.} Reaching a nonzero vector of the
planted subspace still takes about $2^k$ draws in expectation, and
recovery is not guaranteed on every instance. The saving is a factor of about $h$ in samples
against Algorithm~1 and at most a constant against Algorithm~2, in a
regime the source paper already solves. What is new is the exact
success probability and the use of plain linear algebra, not a
complexity breakthrough.

\section{Preliminaries}
\label{sec:prelim}

Write $T$ for the alternating trilinear form of the cubic part of $f$:
$T(e_i,e_j,e_l)$ is the coefficient of $x_ix_jx_l$ for distinct
$i,j,l$, $T$ is symmetric under permutation and zero on repeated
indices. For $a\in\F_2^n$ the \emph{contraction} is the alternating
bilinear form $M_a(x,y)=T(a,x,y)$, viewed as a matrix.

\begin{definition}[Planted distribution $\mathcal{P}_3(n,h)$]
Sample the coefficients $T(e_i,e_j,e_l)$, $i<j<l$, of an alternating
form independently and uniformly, set those with $i,j,l\le h$ to zero,
and apply a uniform $A\in\mathrm{GL}(n,\F_2)$; the planted subspace
$U$ is the image of $\operatorname{span}(e_1,\dots,e_h)$.
For each fixed $A$, the change of basis maps the forms vanishing on
$\operatorname{span}(e_1,\dots,e_h)^3$ linearly and bijectively onto
those vanishing on $U^3$. Hence, conditionally on $U$, the form $T$ is
uniform on the vector space of alternating forms vanishing on $U^3$,
and in \emph{every} basis adapted to $U$ the coefficients on triples
not wholly inside $U$ are i.i.d.\ uniform bits.
\end{definition}

Throughout, $k=n-h$, $d=2h-n=h-k$, and $U$ is the planted subspace,
of codimension $k$. Probabilities are conditional on $U$, and proofs
fix a basis $a=u_1,u_2,\dots,u_h$ of $U$ extended by $w_1,\dots,w_k$
to a basis of $\F_2^n$.

\begin{lemma}[Rank bound; see the proof of {\cite[Thm.~67]{blaser2026}}]
\label{lem:rankbound}
If $a\in U$ then $\rank M_a\le 2k$.
\end{lemma}
\begin{proof}
In a basis $u_1,\dots,u_h,w_1,\dots,w_k$ adapted to $U$, every entry
$M_a(u_i,u_{i'})=T(a,u_i,u_{i'})$ vanishes, because all three arguments
lie in $U$. The matrix of $M_a$ is therefore supported on the $k$ rows
and the $k$ columns indexed by $w_1,\dots,w_k$, and such a matrix has
rank at most $2k$. The rank does not depend on the basis.
\end{proof}

\begin{lemma}[Kernel containment]
\label{lem:kernel}
If $a\in U$ and $\rank M_a=2k$, then $\kerop M_a\subseteq U$.
More generally, if $\rank M_a=2r$ then
$\operatorname{codim}_{\kerop M_a}(\kerop M_a\cap U)\le k-r$.
\end{lemma}
\begin{proof}
$M_a$ is alternating of rank $2r$, so its maximal isotropic subspaces
have dimension $n-r$, and $U$ is isotropic of dimension $n-k$ because
$a\in U$ and $T|_{U^3}=0$. If $r=k$, then $U$ is maximal isotropic and
so contains the radical $\kerop M_a$: adjoining a radical vector to an
isotropic subspace keeps it isotropic, so a radical vector outside $U$
would enlarge $U$. For the deficiency statement, $M_a$ descends to a
nondegenerate form on $\F_2^n/\kerop M_a$ (dimension $2r$), into which
$U/(U\cap\kerop M_a)$ injects isotropically, so
$\dim U-\dim(U\cap\kerop M_a)\le r$, i.e.\
$\operatorname{codim}_{\kerop M_a}(\kerop M_a\cap U)\le k-r$.
\end{proof}

\section{The algorithm}

\begin{enumerate}
\item Sample uniform $a$; keep it if $\rank M_a=2k$.
\item $K=\kerop M_a$; discard $a$ unless $T$ vanishes on $K^3$
  (necessary for $K\subseteq U$).
\item $C(K)=\{v:T(v,\kappa,\kappa')=0\ \forall\kappa,\kappa'\in K\}$
  by binary linear algebra.
\item If $\dim C(K)>h$, peel. Let $\omega$ be the restriction of $T$
  to the current space. If $\omega\ne0$, any triple with
  $\omega_{abc}=1$ determines at most $7$ candidate functionals $\ell$
  via $\ell_j=\ell_a\omega_{bcj}+\ell_b\omega_{acj}+\ell_c\omega_{abj}$
  (Lemma~\ref{lem:peel}); pass to a candidate hyperplane $\ker\ell$
  on which $T$ vanishes, and repeat until the dimension is $h$.
  If $\omega=0$, any hyperplane will do.
\item Accept only a verified $h$-dimensional cubic-free space; then
  enumerate the $2^k$ quadratic residuals exactly.
\end{enumerate}
By Lemma~\ref{lem:peel}, step~4 finds every cubic-free hyperplane, so
it is complete when $\dim C(K)=h+1$. With larger excess it needs a
cubic-free space of dimension greater than $h$ to exist, and
otherwise the sample is discarded. This strict variant is the one
analysed and benchmarked below. Accepting
$\rank M_a<2k$, or descending through unverified hyperplanes, are
heuristic extensions used only in the repository record. Verification
in step~5 makes the procedure zero-error with a bounded sampling
budget: it returns a verified independent space or reports failure.

\begin{lemma}[Peeling candidates]
\label{lem:peel}
Let $\omega\ne0$ be an alternating $3$-form on an $(m+1)$-dimensional
space with a fixed basis, and $(a,b,c)$ a triple of indices with
$\omega_{abc}=1$. Every nonzero linear functional $\ell$ with
$\ell\wedge\omega=0$ satisfies
$\ell_j=\ell_a\omega_{bcj}+\ell_b\omega_{acj}+\ell_c\omega_{abj}$
for all $j$, with $(\ell_a,\ell_b,\ell_c)\ne0$. So there are at most
$7$ such $\ell$, at most one for each nonzero choice of
$(\ell_a,\ell_b,\ell_c)$. For nonzero $\ell$, $\omega$ vanishes on
$\ker\ell$ if and only if $\ell\wedge\omega=0$.
\end{lemma}
\begin{proof}
In characteristic $2$, evaluating the $4$-form $\ell\wedge\omega$ on
basis vectors gives
\[
  (\ell\wedge\omega)(e_a,e_b,e_c,e_j)
  =\ell_a\omega_{bcj}+\ell_b\omega_{acj}+\ell_c\omega_{abj}
   +\ell_j\omega_{abc}.
\]
If $\ell\wedge\omega=0$ and $\omega_{abc}=1$, this is the stated
formula for $\ell_j$. It determines $\ell$ from
$(\ell_a,\ell_b,\ell_c)$, and gives $\ell=0$ if that triple is zero,
which proves the first claim. For the second, extend a nonzero $\ell$
to a basis $\ell=\ell^1,\ell^2,\dots,\ell^{m+1}$ of the dual space and
expand $\omega$ in the monomials $\ell^p\wedge\ell^q\wedge\ell^r$.
Both $\omega|_{\ker\ell}=0$ and $\ell\wedge\omega=0$ hold exactly when
every monomial of $\omega$ contains $\ell^1$.
\end{proof}

\section{Main theorem}
\label{sec:proof}

\begin{theorem}
\label{thm:main}
Let $T\sim\mathcal{P}_3(n,h)$ with planted subspace $U$, let $a$ be a
fixed nonzero vector of $U$, let $d=h-k$, and assume
$\binom{d-1}{2}\ge k$. Then, conditionally on $U$,
\[
  \Pr\bigl[\rank M_a=2k\ \text{and}\ C(\kerop M_a)=U\bigr]
  =\prod_{i=0}^{k-1}\Bigl(1-2^{i-(h-1)}\Bigr)
   \prod_{i=0}^{k-1}\Bigl(1-2^{i-\binom{d-1}{2}}\Bigr).
\]
\end{theorem}

The proof separates the two rank conditions. Write
$B'_{ij}=T(a,u_i,w_j)$ for $i=2,\dots,h$, $j=1,\dots,k$, an
$(h-1)\times k$ matrix, and $U'=\operatorname{span}(u_2,\dots,u_h)$.

\begin{lemma}[Block rank]
\label{lem:block}
$\rank M_a=2k$ if and only if $B'$ has full column rank $k$.
Moreover $B'$ is a uniform random $(h-1)\times k$ binary matrix.
\end{lemma}
\begin{proof}
In the ordered basis $(a,U',W)$, $W=\operatorname{span}(w_j)$,
\[
  M_a=\begin{pmatrix}
  0&0&0\\ 0&0&B'\\ 0&B'^{\top}&D
  \end{pmatrix},
  \qquad D_{jj'}=T(a,w_j,w_{j'}),
\]
since $T(a,a,\cdot)=0$ and $T$ vanishes on $U^3$.
As a map, $( \alpha,y,z)\mapsto(0,\;B'z,\;B'^{\top}y+Dz)$.
If $\rank B'=k$: the $z$-part contributes an image of dimension $k$
in the $U'$-coordinates, and the $y$-part with $z=0$ contributes a
further $k$ dimensions supported on the $W$-coordinates, totalling
$2k$. If $\rank B'=r<k$: every output has $U'$-component in
$\operatorname{col}(B')$ and arbitrary $W$-component, so the image
has dimension at most $r+k<2k$.
Uniformity: the entries $T(a,u_i,w_j)$ are coefficients of distinct
unordered triples $\{a,u_i,w_j\}$, none wholly inside $U$, hence
i.i.d.\ uniform under $\mathcal{P}_3(n,h)$.
\end{proof}

Consequently, by the standard sequential count (the $(i+1)$-st column
avoids the span of the previous $i$ with probability
$1-2^{i-(h-1)}$),
\begin{equation}
  \Pr[\rank M_a=2k]=\prod_{i=0}^{k-1}\Bigl(1-2^{i-(h-1)}\Bigr).
  \label{eq:factor1}
\end{equation}

\begin{lemma}[Kernel structure]
\label{lem:kstruct}
On the event $\rank M_a=2k$, $\kerop M_a=\langle a\rangle\oplus K'$
where $K'=\{x\in U':B'^{\top}x=0\}$ has dimension $d-1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:kernel}, $\kerop M_a\subseteq U$, and
$\dim\kerop M_a=n-2k=d$. For $x=\alpha a+x'\in U$, $M_ax=0$ iff
$B'^{\top}x'=0$ (pairings with $U$ and with $a$ vanish identically;
pairing with $w_j$ gives $(B'^{\top}x')_j$, the $a$-coordinate
contributing $T(a,a,w_j)=0$). Hence
$\kerop M_a=\{\alpha a+x':B'^{\top}x'=0\}$, of dimension
$1+(h-1-k)=d$.
\end{proof}

\begin{lemma}[Constraint space]
\label{lem:cspace}
On the same event, $C(\kerop M_a)=U$ if and only if the linear map
\[
  \psi:\operatorname{span}(W)\longrightarrow\F_2^{\binom{d-1}{2}},\qquad
  \psi(w)=\bigl(T(w,\kappa_p,\kappa_q)\bigr)_{p<q},
\]
is injective, where $\kappa_1,\dots,\kappa_{d-1}$ is a basis of $K'$
determined by $B'$.
Conditionally on $B'$, $\psi$ is a uniform random
$\binom{d-1}{2}\times k$ binary matrix.
\end{lemma}
\begin{proof}
Write $K=\kerop M_a$. Then $U\subseteq C(K)$, because $K\subseteq U$
and $T$ vanishes on $U^3$. Pairs in $K$
involving $a$ impose no condition, since
$T(v,a,\kappa)=T(a,\kappa,v)=0$ for $\kappa\in\kerop M_a$; diagonal
pairs vanish as $T$ is alternating. Writing $v=u+w$ with
$u\in U$, $w\in\operatorname{span}(W)$, the remaining conditions are
exactly $\psi(w)=0$, proving the first claim.
For uniformity: the entries of $\psi$ are linear forms in the
coefficients $T(w_j,u_i,u_{i'})$, $2\le i<i'\le h$. These triples
contain exactly one $W$-element and two $U$-elements different from
$a$; they are disjoint from the triples $\{a,u_i,w_j\}$ defining
$B'$, hence independent of $B'$ under $\mathcal{P}_3(n,h)$. For fixed
$j$, restriction of alternating forms on $U'$ to $K'$ is a linear
surjection (extend a basis of $K'$ and extend forms by zero), and the
$j$ blocks involve disjoint coefficients, so $\psi$ is uniform over
all $\binom{d-1}{2}\times k$ matrices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:block} the first event has probability
\eqref{eq:factor1} and depends only on the $B'$-coefficients. Given
any realisation of $B'$ (in particular on the first event), $K'$ is
fixed and by Lemma~\ref{lem:cspace} the second event is that a
uniform $\binom{d-1}{2}\times k$ matrix has full column rank, with
probability
$\prod_{i=0}^{k-1}\bigl(1-2^{i-\binom{d-1}{2}}\bigr)$,
independent of the first event's coefficients. Multiplying gives
the claimed equality. If $\binom{d-1}{2}<k$, the map $\psi$ cannot be
injective and the probability is $0$.
\end{proof}

\begin{corollary}[Sample complexity]
\label{cor:samples}
Let $T\sim\mathcal{P}_3(n,h)$ with $\binom{d-1}{2}\ge k$, and run the
algorithm on $N=t\cdot2^k$ independent uniform samples. With
probability at least
\[
  P_{\mathrm{event}}\cdot\bigl(1-e^{-t(1-2^{-h})}\bigr)
\]
over the instance and the samples, it outputs a verified
$h$-dimensional independent space, where $P_{\mathrm{event}}$ is the
probability in Theorem~\ref{thm:main}. In particular the first
in-subspace sample succeeds with probability $P_{\mathrm{event}}$,
whereas Algorithm~1 of~\cite{blaser2026} needs $h$ linearly
independent in-subspace samples, about $h+1.6$ in-subspace samples in
expectation.
\end{corollary}
\begin{proof}
A sample lies in $U\setminus\{0\}$ with probability $(2^h-1)/2^n$, so
the probability that none of the $N$ samples does is
$\bigl(1-(2^h-1)2^{-n}\bigr)^N\le e^{-t(1-2^{-h})}$. The samples are
independent of $T$. Conditionally on $U$ and on the samples, the first
sample $a^\ast$ in $U\setminus\{0\}$ is therefore a fixed nonzero
vector of $U$, and by Theorem~\ref{thm:main}, with probability
$P_{\mathrm{event}}$ over $T$ we have $\rank M_{a^\ast}=2k$ and
$C(\kerop M_{a^\ast})=U$. On that event the algorithm, unless it has
already output a verified space, keeps $a^\ast$ in step~1, passes
step~2 because $\kerop M_{a^\ast}\subseteq U$, obtains $U$ in step~3
with no excess, and $U$ passes verification. Multiplying the two
probabilities gives the bound.
\end{proof}

The bound tends to $P_{\mathrm{event}}$, not to $1$, as $t$ grows.
Samples of one instance share the same $T$, so their success events
are dependent and cannot be treated as independent trials.

\section{Experiments}

All experiments are CPU-only, single runs on a shared machine unless
stated; correctness (cubic-freeness, exact $Z$) is always verified
exactly, while timings are measurements, not guarantees.

\paragraph{Genuine $\mathcal{P}_3$ head-to-head.}
The script \texttt{clean/regen\_uniform.py} of the released package
generates genuine $\mathcal{P}_3$ instances (uniform alternating
cubic, uniform $\mathrm{GL}$ basis change; $n=32$, $k=12$) and runs
both methods on the same instances with the same verification:

\begin{center}
\footnotesize
\begin{tabular}{lcc}
\toprule
 & Ours & Algorithm~1~\cite{blaser2026}\\
\midrule
Solved (100 instances) & 100/100 & 92/100\\
Mean samples incl.\ failures [95\% CI] & 4{,}368 [3{,}377--5{,}359]
  & 84{,}290 [81{,}008--87{,}571]\\
\bottomrule
\end{tabular}
\end{center}

For comparison, the first in-subspace sample arrives after about
$2^k\approx4{,}100$ samples and succeeds with probability
$P_{\mathrm{event}}\approx0.990$. Algorithm~1 needs
$2^k(h+1.6)\approx88{,}500$ samples to collect $h$ independent
in-subspace vectors. A vector outside $U$ passes its rank test with
probability $6.9\times10^{-7}$, the chance that a uniform alternating
form on $\F_2^{31}$ has rank at most $24$. So about $6\%$ of its runs
are predicted to end in a false acceptance, and its predicted mean is
about $88{,}000$ samples; the measured mean is $1.8$ standard errors
below that. All eight Algorithm~1 failures were of this kind: a span
of $h$ vectors that failed verification. This is a finite-size effect,
since the guarantee of~\cite[Thm.~67]{blaser2026} is asymptotic. Our
method used fewer samples on every instance, and in all $100$
instances its output was the planted subspace itself. An earlier
100-instance comparison using a non-alternating uniform generator
gave mean samples $3{,}850$ vs $86{,}734$ with the same conclusion;
the sparse-ensemble results and large-$n$ end-to-end timings
($n$ up to $256$; exact contractions at codimensions $14$ and $16$)
are reported in the repository record and carry additional caveats
(out-of-distribution ensembles, single-run timings), so they are not
headline claims here.

\section{Limitations}

\begin{itemize}
\item A nonzero in-subspace sample takes about $2^k$ draws in
  expectation, and Theorem~\ref{thm:main} is a probability over
  instances, not a guarantee for each one; codimension $16$
  costs minutes per instance on one CPU. No subexponential claim.
\item Algorithm~2 of~\cite{blaser2026} is not implemented here. An
  earlier comparison used a substitute for its shrunk-subspace
  step~\cite{iqs2018} and is \emph{withdrawn}; no experimental claim
  about Algorithm~2 is made.
\item Peeling at excess $\ge2$ and all sparse-ensemble recovery are
  heuristic; only verified outputs are trusted.
\item Timings are single-run wall-clock measurements on a shared
  machine and varied by up to $2.3\times$ on reruns.
\item This proof has been checked computationally (exact enumeration
  at small parameters and Monte Carlo on genuine tensors, in the
  repository audit) but, at the time of writing, not yet by an
  independent human reader.
\end{itemize}

\section{Reproducibility and disclosure}

Code and audit artifacts are in the accompanying repository. The
released package is \texttt{clean/}:
\begin{itemize}
\item \texttt{python3 clean/reproduce.py} runs the solver and
  end-to-end checks in seconds;
\item the table above is regenerated by\\
  \texttt{python3 clean/regen\_uniform.py --instances 100}\\
  (add \texttt{--workers} to run instances in parallel).
\end{itemize}

\paragraph{AI disclosure.} This work was produced with four AI
systems: Ternary Bonsai 2.5 27B (experimental platform and coordinate
hybrid solver), Muse Spark 1.3 (recovery pipeline, measurements and
manuscript), Claude Fable~5.2 (independent hostile audit and the
single-sample theorem), and Claude Opus~5.5 (applied the audit's
corrections and parallelised the benchmark script). Every reported recovery was verified exactly;
Theorem~\ref{thm:main} was checked by exhaustive enumeration at small
parameters and by Monte Carlo sampling.

\end{document}